\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}
\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{removable-circuits}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{removable-circuits}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{removable-circuits}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{removable-circuits}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{removable-circuits}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{removable-circuits}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}% (\prevgraf reads as 0 inside \write)
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AGZ94\endcsname{%
  Brian Alspach, Luis Goddyn and Cun-Quan Zhang.
  \href{https://doi.org/10.1090/S0002-9947-1994-1181180-1}{\emph{Graphs with the circuit cover property}}.
  Trans. Amer. Math. Soc. \textbf{344}(1) (1994), 131--154.}
\expandafter\def\csname paper@AZ93\endcsname{%
  Brian Alspach and Cun-Quan Zhang.
  \href{https://doi.org/10.1016/0012-365X(93)90135-G}{\emph{Cycle covers of cubic multigraphs}}.
  Discrete Math. \textbf{111}(1--3) (1993), 11--17.}
\expandafter\def\csname paper@BGHM13\endcsname{%
  Gunnar Brinkmann, Jan Goedgebeur, Jonas H\"agglund and Klas Markstr\"om.
  \href{https://doi.org/10.1016/j.jctb.2013.05.001}{\emph{Generation and properties of snarks}}.
  J.~Combin. Theory Ser.~B \textbf{103}(4) (2013), 468--488.}
\expandafter\def\csname paper@F88\endcsname{%
  Herbert Fleischner.
  \emph{Some blood, sweat, but no tears in Eulerian graph theory}.
  Congr. Numer. \textbf{63} (1988), 8--48.}
\expandafter\def\csname paper@FBZZ19\endcsname{%
  Herbert Fleischner, Behrooz Bagheri Gh., Cun-Quan Zhang and Zhang Zhang.
  \href{https://doi.org/10.1016/j.jctb.2018.11.008}{\emph{Cycle covers (III)---Compatible circuit decomposition and $K_5$-transition minor}}.
  J.~Combin. Theory Ser.~B \textbf{137} (2019), 25--54.}
\expandafter\def\csname paper@GHM97\endcsname{%
  Luis A. Goddyn, Jan van den Heuvel and Sean McGuinness.
  \href{https://doi.org/10.1006/jctb.1997.1775}{\emph{Removable circuits in multigraphs}}.
  J.~Combin. Theory Ser.~B \textbf{71}(2) (1997), 130--143.}
\expandafter\def\csname paper@GRV26\endcsname{%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026). Statements are numbered as in
  \href{https://arxiv.org/abs/2411.12606v4}{arXiv:2411.12606v4}.}
\expandafter\def\csname paper@LZ01\endcsname{%
  Hong-Jian Lai and Cun-Quan Zhang.
  \href{https://doi.org/10.1002/jgt.10003}{\emph{Hamilton weights and Petersen minors}}.
  J.~Graph Theory \textbf{38}(4) (2001), 197--219.}
\expandafter\def\csname paper@Z10\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1016/j.jctb.2010.01.001}{\emph{Cycle covers (I)---Minimal contra pairs and Hamilton weights}}.
  J.~Combin. Theory Ser.~B \textbf{100}(5) (2010), 419--438.}
\expandafter\def\csname paper@Z12\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1017/CBO9780511863158}{\emph{Circuit Double Cover of Graphs}}.
  London Math. Soc. Lecture Note Ser. \textbf{399}, Cambridge University Press, Cambridge (2012).}
\expandafter\def\csname paper@Z16\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1016/j.jctb.2016.04.001}{\emph{Cycle covers (II)---Circuit chain, Petersen chain and Hamilton weights}}.
  J.~Combin. Theory Ser.~B \textbf{120} (2016), 36--63.}

\title[Graph Puzzles IV.7-preview: Removable circuits]{Graph Puzzles IV.7-preview: Removable circuits in cycle permutation graphs and minimal contra pairs}
\author{Nikolay Ulyanov + AI-Slop}
\date{27 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.7-preview: Removable circuits in cycle permutation graphs and minimal contra pairs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove the conjecture of Fleischner and Jackson on minimal contra
pairs and the prism conjecture of Goddyn on removable circuits. Let a
loopless cubic graph be displayed as two induced circuits, the rims,
joined by a perfect matching. Unless the rims are the two
complementary pentagons of the Petersen graph, some circuit can have
its rim edges deleted leaving a $2$-connected graph. The two rims are
prescribed in advance, as Goddyn's conjecture requires. In the
language of weighted circuit covers it follows that the Petersen graph
with weight two on a perfect matching and weight one on the two
remaining pentagons is the unique minimal contra pair. The main step
is a reduction theorem for a cubic multigraph with a perfect matching,
two alternating Hamilton circuits and one protected matching edge.
Suppose that each edge outside the matching lies on exactly one of
the two Hamilton circuits. Either some alternating circuit avoiding
the protected edge can have its nonmatching edges deleted leaving a
connected bridgeless graph, or successive reductions of digons leave
a single matching edge and two links parallel to it. We apply the
theorem to consecutive members of the chain of circuits that covers a hypothetical exception after
the deletion of one matching edge.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
This paper proves two conjectures on circuit covers of cubic graphs.
The first is due to Fleischner and Jackson. In the form given by
Zhang~\bothcite{Z10} in his study of minimal contra pairs, it asserts
that the Petersen graph with its standard weight is the only such
pair; it goes back to a survey of Fleischner~\bothcite{F88} on
Eulerian graphs. The second is the prism conjecture of Goddyn on
removable circuits. Both follow from one theorem about cubic graphs
that consist of two circuits and a perfect matching between them
(\Cref{thm:display}).

\subsection{Removable circuits}

Graphs are finite and may have parallel edges. A \emph{circuit} is a
connected $2$-regular subgraph, so two parallel edges form a circuit
of length two. The deletion of a set of edges keeps every vertex. A
\emph{display} of a cubic graph $G$ consists of two disjoint induced
circuits that together cover $V(G)$. These circuits are the
\emph{rims}, and the remaining edges, the \emph{spokes}, form a perfect
matching between the rims. A cubic graph with a display is a
\emph{cycle permutation graph}, and the union $F$ of the rims is a
permutation $2$-factor in the terminology of Goedgebeur, Renders and
Van Overberghe~\bothcite{GRV26} on the generation of these graphs. We
consider loopless graphs, so every rim has length at least two. A
circuit $D$ of $G$ is \emph{removable} for the display if
\[
  G-\bigl(E(D)\cap E(F)\bigr)
\]
is $2$-connected. A removable circuit alternates between rim edges and
spokes, since a vertex at which it used both rim edges would have
degree one in this graph.

Give the two ends of each spoke the same label, so that each rim is a
cyclic order of the labels. The \emph{standard Petersen display} has
rims of length five such that no two labels are adjacent on both
rims. The two rims then traverse complementary pentagons on the five
labels, and $G$ is the Petersen graph.

\begin{theorem}\label{thm:display}
Every display of a loopless cubic graph other than the standard
Petersen display has a removable circuit. The standard Petersen
display has none.
\end{theorem}

Goddyn, van den Heuvel and McGuinness~\bothcite{GHM97} study
removable circuits in a general multigraph $H$, where a circuit $C$ is
removable if $H-E(C)$ is $2$-connected. For a permutation $\sigma$ of
$\{1,\dots,n\}$ the \emph{$\sigma$-prism} consists of two disjoint
circuits $v_1\cdots v_n$ and $u_1\cdots u_n$ together with two
parallel edges joining $v_i$ to $u_{\sigma(i)}$ for each~$i$
\citep[p.~141]{GHM97}. The following conjecture was posed by Goddyn in
a lecture of 1991 and is stated in \citep{GHM97}.

\begin{conjecturenn}[Prism conjecture; Goddyn {\citep[Conjecture~4.4]{GHM97}}]
Let $n\ge 2$ and let $\sigma$ be a permutation of $\{1,\dots,n\}$. If
the $\sigma$-prism has no removable circuit other than its digons, then
it is the Petersen graph with the edges of one perfect matching
doubled.
\end{conjecturenn}

A $\sigma$-prism is a display with every spoke doubled. Goedgebeur,
Renders and Van Overberghe formulate the conjecture for cycle
permutation graphs: the Petersen graph should be the only one in which
no permutation $2$-factor admits a removable circuit
\citep[Conjecture~3]{GRV26}. \Cref{thm:display} proves both forms, and
the second in the stronger sense that the permutation $2$-factor may
be prescribed.

\begin{corollary}\label{cor:goddyn}
The prism conjecture is true. Moreover, every display of a cycle
permutation graph other than the Petersen graph has a removable
circuit, and no display of the Petersen graph has one.
\end{corollary}

\Needspace{5\baselineskip}
The prism conjecture was known when the underlying simple graph
is $3$-edge-colourable or has no Petersen minor \citep[p.~141]{GHM97}.
For the version in which the permutation $2$-factor may be chosen,
Brinkmann, Goedgebeur, H\"agglund and Markstr\"om~\bothcite{BGHM13}
verified the assertion for permutation snarks on at most $36$ vertices
\citep[Observation~4.4]{BGHM13}. Goedgebeur, Renders and Van Overberghe
report the bound of $48$ vertices \citep[Observation~2]{GRV26}.

\subsection{Minimal contra pairs}

Let $G$ be a bridgeless cubic graph and let $w\colon E(G)\to\{1,2\}$.
Edges of weight one are \emph{light} and edges of weight two are
\emph{heavy}. We use the definitions of Zhang for such weights
\citep[pp.~419--423]{Z10}. The weight $w$ is \emph{Eulerian} if
every edge cut has even total weight, and \emph{admissible} if it is
Eulerian and no edge has more than half of the total weight of an edge
cut containing it. A \emph{faithful cover} of $(G,w)$ is a family of
circuits of $G$ such that every edge $e$ lies in exactly $w(e)$ of its
members. Alspach, Goddyn and Zhang~\bothcite{AGZ94} proved that every
admissible weight on a graph without a Petersen minor has a faithful
cover \citep[Theorem~1]{AGZ94}. An admissible pair $(G,w)$ with no
faithful cover is a \emph{contra pair}. A contra pair is
\emph{minimal} if no circuit of $G$ can have its light edges deleted
leaving a bridgeless graph, and for every heavy edge $e$ the pair
$(G-e,w)$ has a faithful cover. Here an edge is a bridge if its
deletion increases the number of components, so a bridgeless graph
may be disconnected. The Petersen graph with weight two on a perfect
matching and weight one elsewhere is a minimal contra pair, the
\emph{standard weighted Petersen graph}. Its light edges form two
pentagons.

\begin{conjecturenn}[Fleischner and Jackson; see {\citep[Conjecture~1.5]{Z10}}]
Let $G$ be a bridgeless cubic graph and let $w\colon E(G)\to\{1,2\}$
be an Eulerian weight. If $(G,w)$ is a minimal contra pair, then it is
the standard weighted Petersen graph.
\end{conjecturenn}

Zhang \citep[Section~7.1]{Z10} gives the original formulation for
permutation graphs and explains the equivalence. Both
\citep[p.~141]{GHM97} and \citep[p.~422]{Z10} cite Conjecture~12
of the survey \citep{F88}. The minimal-pair formulation appears as
Conjecture~3.5.1 in the monograph of Zhang~\bothcite{Z12} on circuit
double covers.

\begin{theorem}\label{thm:weighted}
The conjecture of Fleischner and Jackson is true: up to isomorphism
of weighted graphs, the standard weighted Petersen graph is the only
minimal contra pair $(G,w)$ with $G$ bridgeless and cubic and
$w\colon E(G)\to\{1,2\}$.
\end{theorem}

The passage from weights to displays is classical. In a minimal
contra pair the heavy edges form a perfect matching and the light
edges form two induced circuits of odd length; this is
\citep[Lemma~4.1]{Z10}, with antecedents in the work of Alspach and
Zhang~\bothcite[-1.7cm]{AZ93} on cubic multigraphs and in
\citep[Section~5]{AGZ94}. A removable circuit for this display
would leave a connected bridgeless graph after deletion of its light
edges, contrary to minimality. Thus \Cref{thm:weighted} follows from
\Cref{thm:display}.

Zhang proved the conjecture assuming the Hamilton weight conjecture
\citep[Theorem~1.9]{Z10}, which Lai and Zhang~\bothcite{LZ01}
established for $3$-connected cubic graphs without a Petersen minor
\citep[Theorem~1.1]{LZ01} \citep[Theorem~16.4.1]{Z12}.
Under the same assumption Zhang~\bothcite{Z16} considered a
bridgeless cubic graph $G$ with an Eulerian weight $w$ in $\{1,2\}$ and
a heavy edge $e=xy$. Suppose $(G-e,w)$ has a faithful cover forming
a circuit chain from $x$ to $y$ and every circuit whose light-edge
deletion leaves a bridgeless graph contains $e$. Then $(G,w)$ is a
Petersen chain with $e$ as its bowstring \citep[Theorem~4.7]{Z16}.
Our proof does not use the Hamilton weight conjecture.

\subsection{The method}

The new ingredient is a reduction theorem for the following
structure. Let $J$ be a cubic multigraph with a perfect matching of
heavy edges and two Hamilton circuits $P$ and $Q$, each alternating
between heavy and light edges, such that every light edge lies in
exactly one of them. Let $e$ be a heavy edge. \Cref{thm:root} states
that either some alternating circuit avoiding $e$ can have its light
edges deleted leaving a connected bridgeless graph, or the pair of
circuits reduces to a single heavy edge by successive contractions of
inner digons. In the language of the third paper of the series, by
Fleischner, Bagheri~Gh., Zhang and Zhang~\bothcite{FBZZ19} on
compatible circuit decompositions, these contractions undo the
operation that generates their family $\langle 2L\rangle$
\citep[Definitions~2.15 and~2.16]{FBZZ19}. When the light edges form
a single Hamilton circuit, the theorem yields the cubic case with
weights in $\{1,2\}$ of a further conjecture of Zhang
\citep[Conjecture~7.3]{Z10}: the graph arises from three parallel
edges by successive expansions of vertices to triangles
(\Cref{cor:chords}).

\Cref{sec:root,sec:geometry} prove the reduction theorem. A
counterexample with the fewest heavy edges has no inner digon. We
compress two segments of the Hamilton circuits to a smaller instance
and transfer the conclusion back, which restricts the two cyclic
orders of the heavy edges along $P$ and~$Q$, viewed as a permutation
with signs. A study of this permutation produces an alternating
circuit of the required kind. \Cref{sec:chains} begins the proof of
\Cref{thm:display}. We delete one spoke of a display without
removable circuits. The faithful covers of the remaining graph are
chains of circuits, and two consecutive members of a chain, with a
new heavy edge inserted between two of their links, form an instance
of the reduction theorem in which the light edges form a Hamilton
circuit. The conclusion forces the inserted edge to cross exactly one
other chord of this circuit. \Cref{sec:final} uses this restriction
for all pairs of links and all deleted spokes and leaves only the two
pentagons. \Cref{sec:weighted} derives \Cref{thm:weighted} and
\Cref{cor:goddyn} and verifies the exceptional display.

\subsection{Conventions}

A connected graph with at least three vertices and maximum degree at
most three is $2$-connected if and only if it is bridgeless. Indeed,
some end of a bridge has a further neighbour and is then a cut vertex,
and at a cut vertex of a bridgeless graph each component of its
complement would receive at least two of its at most three edges. We
use this equivalence for the graph $G-(E(D)\cap E(F))$ throughout. A
graph is \emph{bridgeless} if no edge is a bridge, and connectedness
is required separately where it is needed.

\section{A rooted reduction}\label{sec:root}

\narrowmeasure
Let $J$ be a cubic multigraph with a specified perfect matching. Call
the matching edges \emph{heavy} and the remaining edges \emph{light}.
A \emph{site} is a heavy edge together with its two ends, called its
\emph{slots}. A circuit of $J$ is \emph{alternating} if its edges are
alternately heavy and light. In this section and the next, $J$ has
two alternating Hamilton circuits $P,Q$ whose sets of light edges
partition all the light edges. Thus each heavy edge belongs to both
circuits, and each slot is an end of one light edge of $P$ and of one
light edge of~$Q$. We call the light edges \emph{links}, and speak of
$P$ links and $Q$ links. No link is a loop. A single site with two
parallel links joining its slots is allowed, and when $J$ has exactly
two sites they are joined by both links of each circuit. At one site
$e$, the \emph{root}, we impose an avoidance condition. The
\emph{marked pair} consists of $J$, the two circuits and the root.

A \emph{success} is an alternating circuit avoiding the heavy edge
$e$ whose light edges can be deleted leaving $J$ connected and
bridgeless. In particular it misses both slots of $e$. Two distinct
sites joined by a link from each of $P,Q$ give a \emph{digon}.
It is \emph{inner} if the links meet the same slot at one or both
sites. Reduce an inner digon by deleting its two links and replacing
the two sites by a single site. Its two slots inherit the two external
incidences at the first and second site, respectively. If the root
participated, the new site is the root. Both Hamilton circuits shorten
in the natural way, and the result is again a marked pair
(Figure~\hyperlink{gp:fig:digon}{1}). We call the marked pair
\emph{reducible} if successive inner digon reductions take it to one
site. These reductions undo the operation that generates the family
$\langle 2L\rangle$ of transitioned $4$-regular graphs in
\citep[Definitions~2.15 and~2.16]{FBZZ19}.

\Needspace{7\baselineskip}
\begin{theorem}[Rooted reduction]\label{thm:root}
A marked pair without a success is reducible.
\end{theorem}

\begin{figure}[htbp]
\hypertarget{gp:fig:digon}{}%
\centering
\begin{tikzpicture}[x=.88cm,y=.88cm, every node/.style={font=\small},
  heavy/.style={line width=1.6pt}, pl/.style={draw=ink,line width=.9pt},
  ql/.style={draw=accent,densely dashed,line width=.9pt},
  slot/.style={circle,fill=black,inner sep=1.6pt}]
\coordinate (i0) at (0,0);
\coordinate (i1) at (1.45,0);
\coordinate (j0) at (3.15,.62);
\coordinate (j1) at (3.15,-.62);
\draw[pl] (-1.6,.6) node[left] {$P$} -- (i0) (i1)--(j0)
   (j1)--(4.65,-.62) node[right] {$P$};
\draw[ql] (-1.6,-.6) node[left] {$Q$} -- (i0) (i1)--(j1)
   (j0)--(4.65,.62) node[right] {$Q$};
\draw[heavy] (i0)--node[above=2pt] {$i$} (i1)
 (j0)--node[right=2pt] {$j$} (j1);
\foreach \p in {i0,i1,j0,j1} {\node[slot] at (\p) {};}
\draw[->,>=Stealth,thick] (5.55,0)--(6.6,0);
\begin{scope}[xshift=7.35cm]
\draw[pl] (-1.1,.6) -- (0,0) (1.45,0)--(2.55,-.6) node[right] {$P$};
\draw[ql] (-1.1,-.6) -- (0,0) (1.45,0)--(2.55,.6) node[right] {$Q$};
\draw[heavy] (0,0)--node[above=2pt] {$ij$} (1.45,0);
\node[slot] at (0,0) {};
\node[slot] at (1.45,0) {};
\end{scope}
\end{tikzpicture}
\caption{An inner digon with the two internal incidences together
at $i$ and separate at $j$. Heavy edges are thick. The solid and
dashed light links distinguish $P$ and $Q$. The slots of $ij$
inherit the external incidences at $i$ and $j$, respectively.}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:digon}{}\fi

We will prove the theorem by studying a counterexample with the fewest
sites. The proof uses reductions at a digon and at two segments of the
orders in which $P$ and $Q$ visit the sites. In the latter we have to
retain enough of the complementary segments to bypass possible
bridges.

\subsection{The local operation}

\begin{lemma}\label{lem:local}
If the marked pair obtained by the reduction of an inner digon has a
success, then so does the original marked pair.
\end{lemma}

\begin{proof}
Call the two links of the digon internal. Each of its two sites has
two further incidences with links, the external ones. At a site where
both internal incidences are at the same slot, both external ones are
at its other slot. Since the digon is inner, the internal incidences
are separate at \emph{at most one} of the two sites.

If the successful circuit of the smaller pair uses the merged site,
expand that passage using
both old heavy edges and one internal light link between them. At a
separate end choose the link on the slot opposite to the chosen external
incidence. With no separate end either link works. The expanded circuit
is simple, and neither site was the root, since the circuit avoids the
root. In the residual the other
internal link and the two heavy edges form a subdivision of the merged
heavy edge between the two remaining external incidences.

If the merged site is unused, both internal light links survive. With
no separate end the expansion replaces the heavy edge by a path with
its middle edge doubled. With one separate end it replaces one slot
by a triangle, with one of its three formerly incident edges at each
vertex of the triangle. In both operations every old route still lifts,
and the new edges lie on circuits. Thus the residual stays connected
and bridgeless.
\end{proof}

From now on fix a counterexample to \Cref{thm:root} with the fewest
sites, a \emph{minimum counterexample}. It has at least two sites. It
has no inner digon: the pair obtained by reducing one would have no
success, by \Cref{lem:local}, so it would be reducible by minimality,
and then the original pair would be reducible as well.

\adaptivemeasure
\subsection{Signed orders}\label{sec:expression}
Read the nonroot sites along $P$ and $Q$, starting with a light edge
leaving the same slot of $e$. Write $d_i=0$ if the two traversals of
site $i$ agree in direction and $d_i=1$ otherwise. We also speak of
positive and negative sites for bits zero and one. Later we allow
independent reversals, complementing every sign bit, including the
one at $e$, upon each single reversal. For consecutive nonroot sites
in both orders let $k$ be zero when their relative orders agree and
one otherwise. The digon between them is inner exactly when at least
one of their bits is $k$. Indeed the corresponding link uses the
exit slot of the first site and the entry slot of the second, in
each traversal.

Encode two orders by an ordered rooted tree whose leaves are the
sites other than $e$, read in $P$-order. An internal node has at
least two children and a bit $k$. To read $Q$, recursively visit
the children in their listed order if $k=0$ and in reverse order
if $k=1$. The leaves retain their own sign bits. Call the tree
\emph{admissible} if every internal node of bit $k$ has an immediate
leaf child of sign $k$, with the sole possible exception of the
tree root when its bit is zero. Empty and one-leaf expressions
are allowed.

\begin{lemma}\label{lem:tree}
Every reducible pair read from a common starting slot has an
admissible tree.
\end{lemma}

\begin{proof}
Induct on the number of reductions. Adjacent internal nodes of
the same bit may be flattened, replacing the child by its children
in their order. This preserves the two readings and admissibility.
If an interior digon was reduced, the merged leaf has sign $k$
equal to the inversion bit of its two sites, since the traversal
through the merged site records their relative order. Replace that
leaf by a node of bit $k$ with its two original leaves. One has sign
$k$. Flatten it into its parent if their bits agree. If the parent
has the other bit, it has lost no matching leaf.

If the reduction used $e$, let $i$ be the other site. It is at an
extreme of each order. The case with no other nonroot sites is
immediate. At the same extreme in both orders, $i$ can be inserted
at that end under a new root of bit zero, flattening as needed.
Indeed the shortened orders then start from the same merged slot.
At opposite extremes the two light links use different slots of
$e$, so they share a slot at $i$ and $d_i=1$. The shortened orders
start on opposite merged slots. Reverse the second of them to apply
induction, then undo this reversal by complementing all internal bits
and leaf signs. Attach $i$ as the required extreme leaf at a new root
of bit one. A former exceptional root now has bit one and is flattened
into the new root, where $i$ provides the required leaf.
\end{proof}

We will use the following observations about admissible trees.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The inversion graph, joining pairs ordered oppositely, has
no induced four-vertex path. At each internal node the graph is a
disjoint union or a complete join, and the four-vertex path and its
complement are both connected. The same unsigned tree representation
exists on every subset by restriction and removal of unary nodes.
\item With at least two leaves, if no inner digon occurs between
consecutive leaves of both readings, the orders agree and all leaves
have bit one. Indeed a deepest internal node with a matching leaf gives
an inner digon, using an adjacent leaf of that node. The only possible
internal node is therefore the exceptional root, and no leaf matches it.
\item If the inversion graph is connected and has at least two
vertices, the root bit must be one. A matching leaf is a vertex of
sign one adjacent to every other vertex.
\end{enumerate}

\subsection{Compression of segments}
Choose two distinct sites $v,w$. In each circuit choose a segment
from $v$ to $w$, excluding the two heavy edges at its ends, so that
the segment has no internal visit to $e$. When $v=e$ either segment
is available on each circuit. Retain the sites internal to both
chosen segments. Between these common sites suppress all
intermediate portions to light links. Put the initial links of
the two orders at a common slot and the final links at a second slot,
and join the slots by a new heavy root $e^*$. A segment without
retained sites becomes a single light link. The smaller graph again
has a pair of alternating Hamilton circuits.

\begin{lemma}\label{lem:lift}
A success in the compressed graph lifts to one in $J$.
\end{lemma}

\begin{proof}
Join the two complementary segments at $v$ and $w$. At an end where
their incidences share a slot simply join them at that slot. At an
end where the slots differ use the heavy edge there. The result is a
connected subgraph $R$ traced by a closed walk. Every bridge of $R$
is traversed twice, so it is a heavy edge visited by both complementary
segments. Such a bridge separates their $v$ ends from their $w$ ends,
since each segment crosses it once.

Expand the successful circuit in the smaller graph. It uses no link
at $e^*$ and so it avoids $v,w$ and also $e$. Each suppressed internal
site of a chosen segment is private to that segment among the two
chosen ones, hence expansion preserves simplicity and alternation.
It deletes no light link of $R$.

Consider the residual after contracting $R$ to a vertex $z$. A slot
of $e^*$, say the one at the $v$ end, is represented as follows.
If the two complementary incidences at $v$ coincide at one slot,
the chosen incidences use the other slot, and the heavy edge $v$
joins this latter slot to $z$. If they use different slots then both
are in $R$ and the smaller slot is represented by $z$ itself. The same
holds at $w$. Thus the smaller heavy edge $e^*$ has been subdivided
at $z$, replaced by a single edge to $z$, or contracted to $z$.

Any retained light link that passes through private sites can be
routed through $z$ by using just its first and last light edges.
Indeed every private site is traversed by the other complementary
segment. These replacements preserve connectedness and bridgelessness,
being subdivisions and vertex identifications. An identification may
create a loop, which affects neither property. The first and last
edges used are distinct for each such link and across links. All
vertices are accounted for. The contracted residual therefore has
no bridge, even after restoring any additional edges.

A bridge of the uncontracted residual outside $R$ would leave the
connected subgraph $R$ on one side of its cut. That cut would
survive contraction, which is impossible. A bridge inside $R$ must
be a bridge of $R$ itself. Take a path between the two slots of
$e^*$ in the smaller
residual avoiding $e^*$, which exists by bridgelessness. Expand it
along its actual links and add the heavy edge at $v$ or $w$ whenever
the chosen incidences there share a slot. This gives a walk from
the $v$ end of $R$ to its $w$ end avoiding every bridge of $R$,
as no site internal to both complementary segments lies on either
chosen segment. It bypasses all such bridges.
\end{proof}

Represent each nonroot site by a point with coordinates its positions
along $P,Q$. For $v,w\ne e$ the retained sites in the lemma are the
points strictly inside the rectangle with opposite corners $v,w$.
For $v=e$ they are the points in any one open quadrant at $w$.
In the minimum counterexample each smaller graph has no success, by
\Cref{lem:lift}, and is therefore reducible. Consequently every such point set has an admissible tree for its two
orders \emph{read from the chosen start towards the chosen end}, by
\Cref{lem:tree}. The bit of a retained site is its old bit
plus, modulo two, the number of segments read in reverse. This
signed conclusion applies, in particular, when the two open intervals
between the specified bounds contain exactly the same set of sites.
On arbitrary subsets of a compressed set we use only the unsigned
restriction property.

\subsection{Exclusion of digons}

\begin{lemma}\label{lem:nodigon}
A minimum counterexample has no digon.
\end{lemma}

\begin{proof}
Suppose two nonroot sites $i,j$ are consecutive in both orders.
Orient the orders to encounter $i,j$ in that order. The starting slots
at $e$ can now differ. Both sites have bit one, as the digon is not
inner. Its two links and two heavy edges give an alternating circuit
avoiding $e$. Delete the two links.

The residual is connected. The prefixes from $e$ to $i$ close up
through $i$ and, if the starting slots differ, through $e$. The suffixes
from $j$ close up likewise. The edge $e$ is retained. Any bridge other
than $e$ would be used twice in one of these closed walks. By reversal
and interchange of $i,j$ we may take it to be a site $h$ internal to
both prefixes. Then $h$ separates both slots of $e$ from those of
$i$, since each prefix crosses $h$ once. In particular $h$ is positive.
All sites of the suffixes are on the $e$ side. Thus the sites strictly
between $h$ and $i$ in one order are exactly the ones strictly between
them in the other, since every such site is on the $i$ side. This
common interval is the strict rectangle for $h,i$. Its admissible
tree gives increasing order by observation~(ii), since it cannot
contain an interior inner digon. The same order conclusion is immediate
for zero or one site. Now $h$ and its next site towards $i$ give an
inner digon, a contradiction.

If $e$ itself is a bridge, both starts coincide and no site is shared
between a prefix and a suffix. The prefix before $i$ in each order is
therefore the same set. Apply the same argument with $e,i$ as bounds.
The prefixes agree in order, giving an inner digon at $e$, even if
the prefixes are empty. Thus the original digon would be successful.

If a digon touches $e$, choose the long segments from $e$ to its other
site in both circuits. Their common interior contains all remaining
sites and has an admissible tree. Its two readings agree as above.
With two or more remaining sites this gives a nonroot digon already
excluded. With one remaining site there is also a nonroot digon.
With just two sites in the whole graph, choose the two light links at
one slot of $e$ to get an inner digon. This excludes every digon.
\end{proof}

\section{The geometry of a minimum counterexample}
\label{sec:geometry}

Write $N$ for the number of sites other than $e$, and $\Gamma$ for
their inversion graph. The horizontal and vertical orders are $P,Q$,
increasing to the right and upwards. Either order may be reversed.
A single reversal complements both $\Gamma$ and the signs. The
following constraints will be used in any of these orientations.

\begin{enumerate}[label=\textup{(\alph*)}]
\item The permutation is simple, in the sense that it has no common
interval of size $2,\ldots,N-1$. Indeed any such interval lies in a
quadrant at a point outside it. By restriction it has an unsigned
tree as in \Cref{sec:expression}. A deepest internal node gives
two sites consecutive in both readings of the interval and hence
a digon, contrary to \Cref{lem:nodigon}.
\item Neither the neighbours nor the nonneighbours of any point
(excluding that point itself) induce a graph containing a four-vertex
path as an induced subgraph. The two inverted quadrants, northwest
and southeast, are completely joined. The two other quadrants have
no edges between them. Each quadrant has no induced four-vertex
path by observation~(i), a property unchanged by complementation.
\item In a southwest or northeast quadrant on at least two points
where $\Gamma$ is connected, there is a point of sign one adjacent
to every other point of that quadrant. In a northwest or southeast
quadrant on at least two points where $\overline\Gamma$ is connected,
there is a point of sign zero adjacent in $\overline\Gamma$ to
every other point there. These are observation~(iii) applied in
the orientations of the two segments towards the point defining
the quadrant. For the latter quadrants one order is reversed,
complementing the signs and the inversion graph.
\end{enumerate}

Call a vertex adjacent to every other vertex of a specified graph
universal in that graph. Write $\ell,r$ for the leftmost and rightmost
points, $a,b$ for the lowest and highest. A corner gives a digon
with $e$, so these points are distinct and $N\ge4$. Reverse $Q$ if
necessary so $\ell$ is below $r$.

\subsection{The four extremes}

\begin{lemma}\label{lem:extremes}
If $\ell,r$ are not consecutive in $Q$ then
\[
 P=\ell,b,c,a,r,\qquad Q=a,\ell,c,r,b
\]
for a single further point $c$. The same assertion holds with the
axes exchanged and the orders normalised as above.
\end{lemma}

\begin{proof}
Put the points other than $\ell,r$ in three sets $A,B,C$, respectively
below $\ell$, above $r$, and strictly between their heights. All three
are nonempty. Here and below, before and after without qualification
refer to the horizontal order.

Fix $c\in C$. All $A$-points before $c$ lie above all $A$-points
after it. Otherwise take $s$ before and $t$ after, with $s$ below $t$.
Then $c,t,\ell,s$ in that order form an induced path in the nonneighbours
of $r$, violating (b). A half-turn gives the same height comparison
for $B$.

The $C$-points increase in height. Indeed if $c,d\in C$ in that
horizontal order are inverted, there is no $A$-point $s$ between them,
since $\ell,s,c,d$ would induce a path among the nonneighbours of $r$.
By rotation there is no $B$-point between them either. Each connected
component of $\Gamma[C]$ is an interval in both restricted orders,
since a point between the ends of an inversion in either order must
be adjacent to at least one of its ends. The preceding exclusions
then make any nonsingleton component a proper common interval of the
full orders, contrary to (a).

If $t\in A$ follows $c$, there cannot be a $B$-point $z$ followed by
an $A$-point $s$ before $c$. Indeed $\ell,s,z,c$ would induce a path
in the neighbourhood of $t$, by the height comparison. Rotating, if
some $B$-point precedes $c$, no $B$-point followed by an $A$-point
can occur after $c$.

If any $A$ occurs before the first $C$, some $B$ must precede such
an $A$. Otherwise $\ell$ and the initial $A$-points are a proper
common interval by the height comparison. Hence all $A$ occur before
the first $C$, by the preceding paragraph. Dually, if any $B$ occurs
after the last $C$, all $B$ occur there. These two alternatives cannot
coexist, since the first requires an earlier $B$. The first alone would
leave $r$ immediately after the final $C$ in both orders, a digon. The
second alone is excluded symmetrically.

Thus only $B$-points occur between $\ell$ and the first $C$, and
only $A$-points between the last $C$ and $r$. Each group is nonempty
to avoid a digon. Each is a common interval by the height comparison,
hence is a singleton. An $A$ between two $C$-points, together with the
initial $B$ and final $A$, would violate the neighbourhood condition
just proved, applied at the later $C$-point. Likewise no $B$ occurs
there. Thus consecutive $C$-points would give a digon, and there is
just one. The two orders follow.
\end{proof}

\subsection{The four regions}
For now suppose both pairs of opposite extremes are consecutive in
the other order. Set
\[
  Q=A,\ell,r,B,\qquad P=X,a,b,Y\quad\text{or}\quad P=X,b,a,Y.
\]
Thus $\ell\in X$, $r\in Y$, $a\in A$ and $b\in B$. Denote the four
remaining regions by
\[
 L=X\cap A,\qquad U=X\cap B,\qquad V=Y\cap A,\qquad R=Y\cap B .
\]
They are the lower left, upper left, lower right and upper right
regions, respectively.

\begin{lemma}\label{lem:slopes}
The heights decrease in $P$-order on $L,R$ and increase on $U,V$.
\end{lemma}

\begin{proof}
First suppose two $U$-points $u_1,u_2$ in $P$-order have a point
$t\in L$ between them. If they were inverted, $\ell,t,u_1,u_2$
would form an induced path in the neighbourhood of $a$. If two
$L$-points $s_1,s_2$ with an intervening point $t\in U$ had increasing
heights, $s_1,\ell,s_2,t$ would form an induced path among the
nonneighbours of $b$. Both contradict (b). A half-turn gives the
other two regions. Exchanging the axes gives the corresponding
conclusions about intervening points along $Q$. If the new vertical
order needs reversal, this swaps increasing and decreasing and
simultaneously exchanges the two types of region.

Consequently a pair violating the asserted slope in one region lies
in one run of that region in each order. The intersection of the two
runs is a common interval. Indeed any point between two points of the
intersection in $P$ belongs to the region. If it lies outside the
specified $Q$-run, its height is beyond both heights, violating the
prescribed slope with one of those two points despite their being
in different $Q$-runs. The other order is symmetric. Such an
intersection containing the offending pair contradicts (a).
\end{proof}

\begin{lemma}\label{lem:signs}
Under the present adjacency assumptions, if $N\ge5$ then
$d_\ell=d_r=1$. Also $d_a=d_b=1$ if $a$ precedes $b$ in $P$, and
$d_a=d_b=0$ otherwise.
\end{lemma}

\begin{proof}
Suppose $d_\ell=0$. The southwest quadrant of $r$ is
$A\cup\{\ell\}$ and $\ell$ is universal in its inversion graph.
By (c) some point of $A$ has sign one and is universal on $A$.
The highest point $\alpha$ of $A$ is either first or last among
$A$ in $P$, since the order there consists of the decreasing
$L$, then $a$, then the increasing $V$. If last with $|A|\ge2$,
$\alpha$ is isolated on $A$, which is impossible. Thus it is first.
A $B$-point must precede $\alpha$, since $\ell,\alpha$ are consecutive
in $Q$ and cannot be consecutive in $P$. Let $u$ be the last such
$B$-point.

The southeast quadrant of $u$ consists of $A$, $r$, and those points
of $B$ after $u$ and below it. All these latter points are in $Y$,
since $b$ is highest and $U$ is increasing. In $\overline\Gamma$,
$r$ is adjacent to all $A$ and $a$ to all these latter points.
This quadrant therefore induces a connected graph in
$\overline\Gamma$, so by (c) it has a universal vertex of sign zero
there. No $B$-point works since it is inverted with $r$. No $A$-point
works either. When $|A|\ge2$, $\alpha$ is universal on $A$ in
$\Gamma$, so none is universal on $A$ in $\overline\Gamma$.
When $|A|=1$ the sole point has sign one. Hence $r$ must be universal
in the complement on this quadrant and have sign zero. In particular
no $B$-point after $u$ is lower than $u$.

Thus the lowest $B$-point precedes $\alpha$. If $B$ is a singleton,
it consists of $b$. Then $\alpha$ cannot lie in $X$ since it follows
$b$, so $\alpha=a$ and $A$ too is a singleton, contrary to $N\ge5$.
Otherwise the lowest $B$-point is in $X$, since it precedes or equals
$u$ and the only possible $B$-point before the first $A$ outside
$X$ is $b$. It is first in $P$ among $B$ by the increase on $U$.
Hence it is isolated on $B$ in $\Gamma$. But the northeast quadrant
of $\ell$ is $B\cup\{r\}$ and requires a sign-one universal vertex
in $\Gamma$. Only $r$ could be universal, and it has sign zero.

This proves $d_\ell=1$. Rotation gives $d_r=1$. Transposing and
normalising the orders gives the assertion about $a,b$.
\end{proof}

\subsection{Exhibiting a successful circuit}
Continue to assume $N\ge5$ and that opposite extremes are adjacent
in the other order. If $d_e=1$, take the entire segment of $P$
from $\ell$ to $r$, including their heavy edges, and return on the
single $Q$-link from $r$ to $\ell$. The circuit alternates because
$d_\ell=d_r=1$. The residual is $e$ and two internally disjoint paths
between its ends. One path uses the initial $P$-link and the initial
portion of $Q$ up to $\ell$, joined by the heavy edge $\ell$, and
the other uses the final $P$-link and the final portion of $Q$ from
$r$, joined by $r$. This gives a success. If $d_e=0$ but $b$ precedes
$a$ in $P$, transpose the orders and reverse the new vertical order
to normalise. Then $d_e=1$ and the same construction applies.

We are left with $d_e=0$, $P=X,a,b,Y$ and all four extreme sites of
sign one. At least one of $U,V$ is nonempty. Otherwise $\ell$ and
the next point in $P$ are consecutive in $Q$ by the decreasing order
on $L$, giving a digon.

For any $i\in U$, its southeast quadrant contains $a,r$. It consists
of the points of $A$ to the right of $i$, those of $B$ to its right
and below it, and $r$. The induced graph in $\overline\Gamma$ is
connected, as $r$ is adjacent there to the indicated $A$-points
and $a$ to the indicated $B$-points, which all lie in $Y$. By (c)
there is a sign-zero point noninverted with the whole quadrant.
Neither $a$ nor $r$ has sign zero. No $B$-point works since it is
inverted with $r$, and no $L$-point works since it is inverted with
$a$. The point therefore lies in $V$. By rotation, starting with
any $j\in V$ we likewise obtain a sign-zero point in $U$.

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:regions}{}%
\centering
\begin{tikzpicture}[x=.49cm,y=.42cm,every node/.style={font=\small}]
\draw[->,>=Stealth] (.4,.4)--(13,.4) node[right] {$P$};
\draw[->,>=Stealth] (.4,.4)--(.4,13) node[above] {$Q$};
\fill[ink!6] (3,.45) rectangle (8,12.55);
\fill[ink!6] (.45,4) rectangle (12.55,8);
\fill[accent!11] (3,4) rectangle (8,8);
\draw[accent,semithick,dashed] (3,4) rectangle (8,8);
\draw[ink!60,dotted,thick] (6.5,.45)--(6.5,12.55)
  (.45,6.5)--(12.55,6.5);
\foreach \x/\y in {2/3,4/2,5/11,9/10,10/5,11/9}
 {\fill (\x,\y) circle [radius=1.8pt];}
\foreach \x/\y/\s/\pos in {1/6/\ell/above,12/7/r/below,6/1/a/left,7/12/b/right}
 {\fill[ink] (\x,\y) circle [radius=2.2pt] node[\pos=1pt] {$\s$};}
\foreach \x/\y/\s/\pos in {3/8/i/above left,8/4/j/below right}
 {\fill[accent] (\x,\y) circle [radius=2.5pt] node[\pos=1pt] {$\s$};}
\foreach \x/\y/\s in {1.5/11.6/U,1.5/1.35/L,11.7/11.6/R,11.7/1.35/V}
 {\node[ink!85] at (\x,\y) {$\s$};}
\begin{scope}[xshift=7.1cm,yshift=2.7cm,x=1cm,y=1cm]
\draw[ink,thick,-{Stealth}] (0,1.22)--(1.05,1.22);
\node[right] at (1.25,1.22) {$P$ from $i$ to $j$};
\draw[ink,thick,-{Stealth}] (.53,.29)--(.53,.87);
\node[right] at (1.25,.58) {$Q$ from $j$ to $i$};
\draw[accent,dashed,fill=accent!11] (0,-.31) rectangle (1.05,.10);
\node[right] at (1.25,-.11) {Empty interior};
\fill (0.53,-.82) circle [radius=1.8pt];
\node[right] at (1.25,-.82) {Other site};
\node[anchor=west,align=left,text width=5.1cm] at (-.14,-1.92)
  {Only points outside both strips occur twice on the complementary segments, apart from $e$.};
\end{scope}
\end{tikzpicture}
\caption{Geometry of the final two turns, illustrated for two orders
with the required slopes. The two strips describe the chosen segments.
The unused corners at upper left and lower right relative to the
rectangle follow from monotonicity on $U$ and $V$.}
\end{figure}
\endgroup
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:regions}{}\fi

Take $i\in U$ of sign zero and then $j\in V$ of sign zero
noninverted with every other point of the southeast quadrant of $i$.
Follow $P$ forward from $i$ to $j$ and $Q$ forward from $j$ to $i$,
using the two heavy edges at the turns. This alternates because
the traversals agree at both turns. Any site interior to both segments
would be to the right of $i$ and below it, but left of $j$ and above
it. This would invert $j$ in the indicated quadrant. Thus the
circuit is simple and avoids $e$ (Figure~\hyperlink{gp:fig:regions}{2}).

The residual is traced by the connected spanning closed walk formed
by the complementary forward segments $P$ from $j$ to $i$ and $Q$
from $i$ to $j$, using the heavy edges $i,j$ at its turns. A bridge
could only be a site traversed twice, once on each segment. It would
separate $i$ and $j$. A closed walk crossing a bridge twice crosses
it in opposite directions. Thus the bridge cannot be $e$, since both
traversals of $e$ agree in direction. Any other such site is outside both coordinate
intervals bounded by $i,j$. No point to the left of $i$ lies above
$i$, by the increasing order of $U$. No point to the right of $j$
lies below $j$, by the increasing order of $V$. Thus a common
exterior site is either left of $i$ and below $j$, or right of $j$
and above $i$. In the first case it occurs after $e$ on both
complementary segments. The portions before it connect both $i$ and
$j$ to $e$, bypassing the site. In the second case it occurs before
$e$ on both, and the portions after it give the bypass. The residual
is bridgeless, giving a success.

\subsection{The remaining orders}
For $N=4$ the lack of digons and our normalisation leave only
\[
 P=\ell,b,a,r,\qquad Q=a,\ell,r,b.
\]
The two noninverted quadrants $\{\ell,a\}$ at $r$ and $\{b,r\}$
at $\ell$ each require a sign-one point by (c). The inverted
quadrants $\{a,r\}$ at $b$ and $\{\ell,b\}$ at $a$ each require
a sign-zero point. There are exactly two of each sign and either
$\ell,r$ have sign one and $a,b$ sign zero or vice versa. In the
first case the direct path and link argument above works when
$d_e=1$. When $d_e=0$, transpose and reverse the new vertical order,
so that the new left and right extremes both have sign one and
$d_e=1$.

For $N=5$ with some pair of opposite extremes nonconsecutive in the
other order, transpose if needed and apply \Cref{lem:extremes}.
The orders are
\[
 P=\ell,b,c,a,r,\qquad Q=a,\ell,c,r,b .
\]
In the southwest quadrant of $r$ the only universal vertex of the
inversion graph is $a$, and in the northeast quadrant of $\ell$ the
only one is $b$. Thus $d_a=d_b=1$. In the southeast quadrant of
$b$ only $r$ is universal in the complement inversion graph. The
northwest quadrant of $a$ likewise forces $\ell$, so $d_\ell=d_r=0$.

Here and in the remaining four-point case use the $P$-links
$\ell b, ar$ and the $Q$-links $a\ell,rb$, together with the four
extreme sites. The circuit alternates by the signs
$d_\ell=d_r=0,\ d_a=d_b=1$. The remaining $P$-segment from $b$ to
$a$, together with those two heavy edges and the two exterior
$Q$-links at $e$, gives a simple path between the ends of $e$.
The remaining $Q$-segment from $\ell$ to $r$, with those heavy edges
and the exterior $P$-links, gives another. The paths may share the
site $c$, which causes no problem since each separately forms a
circuit with $e$. Their union with $e$ is the connected spanning
bridgeless residual.

This exhausts the cases for a minimum counterexample and proves
\Cref{thm:root}.\qed

\subsection{The case of a Hamilton circuit of light edges}
Here is the form we will use. The triangle expansion conclusion gives
the cubic $\{1,2\}$-weighted case of \citep[Conjecture~7.3]{Z10},
with the construction in \citep[Definition~1.4]{Z10}. Indeed, in
that case the light edges form a Hamilton circuit and every circuit
whose light-edge deletion is bridgeless contains the specified heavy
edge. The other edges form a perfect matching by cubicity, and the
deletion hypothesis in particular precludes a success.
The first step is the two-circuit argument of
\citep[Lemma~3.5]{Z10}.

\begin{corollary}\label{cor:chords}
Let $J$ consist of a Hamilton circuit of light edges and a perfect
matching of heavy edges. Distinguish a heavy edge $e$ and suppose
there is no success avoiding $e$. Draw the matching as chords of
the light circuit, with two chords adjacent in the intersection
graph if their ends alternate. Then the intersection graph is a
tree, and $J$ is obtainable from two vertices joined by three
parallel edges by successively expanding vertices to triangles.
\end{corollary}

\begin{proof}
Alternate two colours around the light circuit. For each colour
match its light edges with the heavy matching by taking the component
circuits of their union. This gives a faithful cover using every
light edge once and every heavy edge twice. Exactly two circuits
contain $e$. If there are others, take a spanning tree of the simple
intersection graph of the circuits that contains the adjacency of
those two. There is a leaf different from them, since they are
adjacent in the tree. Dropping this leaf leaves a connected spanning
union of circuits, as every vertex lies on two different circuits.
Thus the leaf circuit is a success, a contradiction. Both circuits
therefore contain every heavy edge and are Hamiltonian. By
\Cref{thm:root} there is a reduction to a single site.

On a light Hamilton circuit with at least two sites, an inner digon
looks like three consecutive ends with labels $b,a,b$. Indeed
one site $a$ contributes the same end to both light links, and
the other must contribute distinct ends, since the light
circuit is connected and has length at least four. Thus $b$ interlaces
exactly $a$. Reduction contracts the triangle on the three vertices,
replacing this triple by a single $a$. It preserves the light
Hamilton circuit and deletes precisely the leaf $b$ of the chord
intersection graph. The one-site graph has three parallel edges and
its chord graph is a single vertex. Reversing the reductions proves
both claims.
\end{proof}

\section{Chains at a deleted spoke}\label{sec:chains}

We prove the first assertion of \Cref{thm:display}. Fix a display with
rims $A,B$ and give the ends of each spoke the same label. Write
$n=|V(A)|=|V(B)|$. If $n=2$, the two spokes and one edge of each rim
form a circuit, and the deletion of its two rim edges leaves a circuit
of length four. Hence this circuit is removable. Let $n\ge3$ and
suppose that no circuit is removable for this display. We show that
the display is the standard Petersen display.

\subsection{The two phases}
A \emph{Tait colouring} is a proper $3$-edge-colouring. The following
case is known \citep[p.~141]{GHM97}; we recall the argument, which is
used again below.

\begin{lemma}\label{lem:tait}
If $G$ has a Tait colouring, then some circuit is removable for the
display.
\end{lemma}

\begin{proof}
Take the component circuits of the three symmetric differences of the
spoke matching with the three colour classes. They cover each rim edge
once and each spoke twice. Their simple intersection graph is
connected, since their union is connected. Dropping a leaf of a
spanning tree of the intersection graph leaves a connected spanning
union of circuits, as each vertex lies on two different circuits. Thus
the dropped circuit is removable.
\end{proof}

Consequently $G$ has no Tait colouring. Hence $n$ is odd, since for
even $n$ one may alternate two colours on each rim.
No pair of labels is consecutive on both rims. Otherwise deleting the
corresponding rim edge on each side and adding the two spokes gives
an even Hamilton circuit and hence a Tait colouring. In particular
$n\ge5$.

Fix \emph{any} spoke $s=uv$, with $u$ on $A$. Call a circuit cover of
$G-s$ faithful if it uses each remaining spoke twice and each rim edge
once. At every vertex except $u,v$ the two circuits meeting there both
use its spoke. At $u,v$ there is just one circuit through each.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:chain}
The circuits of a faithful cover of $G-s$ can be listed as
$C_1,\ldots,C_t$ with $t\ge2$ so that $u$ lies on $C_1$, $v$ lies on
$C_t$, and two of them share a vertex exactly when they are
consecutive in the list.
\end{lemma}

\begin{proof}
The intersection graph of the circuits is connected, as before. If any
spanning tree of it had a leaf whose circuit missed $u$ and $v$, that
circuit would be removable, by the argument of \Cref{lem:tait} and
restoration of $s$. There are at least two circuits since a spoke is
covered twice. Thus $u$ and $v$ are on different circuits and every
spanning tree is a path with these two circuits as its ends. There
can be no further edge of the intersection graph, since adding a
chord and removing the first path edge along the bypassed interval
would give a different leaf.
\end{proof}

Let $X_i$ be the set of labels of the spokes common to $C_i$ and
$C_{i+1}$. These nonempty sets partition the spokes other than $s$. With
$X_0=X_t=\varnothing$, the spokes of $C_i$ are exactly those of
$X_{i-1}\cup X_i$. Each circuit crosses between the rims evenly
many times, so every $|X_i|$ is even.

Suppress $u$ and $v$, distinguishing their two replacement edges.
On the resulting even rims alternate two colours and for each
colour separately combine its edges with all the remaining spokes.
Taking the component circuits and expanding the replacement edges
gives a faithful cover. At each suppressed vertex the replacement
edge specifies its unique passage. Conversely, colouring the nodes of the path
of a faithful cover alternately induces just such a rim colouring,
since the two circuits at each ordinary vertex have different
colours. There are exactly two faithful covers. They use different
pairings of the rim edges at every remaining spoke, since toggling
the phase on just one rim changes the pairing there. Use the cover
in which the two replacement edges have the same colour. Then $C_1$
and $C_t$ have the same colour, so $t$ is odd and $t\ge3$.

\subsection{Two neighbouring circuits}
For each $i<t$, keep the union of $C_i$ and $C_{i+1}$ and suppress
every degree-two vertex. Its unsuppressed sites are the spokes in
$X_i$ with their ends. Write $P$ and $Q$ for the links contributed
by $C_i$ and $C_{i+1}$, respectively. These are disjoint perfect
matchings of light links (parallel copies always kept distinct), and each with the heavy edges forms a
Hamilton circuit. The expanded links have mutually disjoint interiors.
A $P$ link is marked if its expansion goes through a spoke of $X_{i-1}$,
or through $u$ if $i=1$. Use $X_{i+1}$, or $v$ if $i=t-1$, to mark
$Q$ in the same way. All unmarked links are single rim edges.

In these auxiliary graphs a faithful cover uses each heavy edge twice
and each light edge once. It necessarily alternates at every vertex,
as two different circuits must use its heavy edge.

\begin{lemma}\label{lem:ham}
The light edges of the compressed graph form a Hamilton circuit $L$.
\end{lemma}

\begin{proof}
The two Hamilton circuits with $P$ and with $Q$ form a faithful cover
of the compressed graph. Any other faithful cover lifts to a faithful
cover of $G-s$ by expanding links and keeping the other original
circuits. The lift is injective: cancelling the unchanged circuits as
a multiset and suppressing the fixed link interiors in the remaining
circuits recovers the compressed cover. At a spoke shared with the
omitted part,
one of the original two local connections is retained, hence both are
retained. Such a spoke exists because $t\ge3$. This excludes the other
phase, so the compressed graph has a unique faithful cover. If the light
2-factor had multiple circuits, a heavy edge would join different ones
by connectivity. Interchanging $P$ and $Q$ on just one such circuit would
give another cover by the two monochromatic matchings together with
the heavy matching, changing the transition at that heavy edge.
\end{proof}

Call two marks \emph{opposite} if one is in $P$ and the other in $Q$.
Choose any opposite marks $p$ in $P$ and $q$ in $Q$. Subdivide them
with one new vertex each, and join these two vertices by a new heavy
edge $e$, giving $J$. The subdivided light circuit is still
Hamiltonian.

\begin{lemma}\label{lem:insert}
The graph $J$ has no success avoiding $e$.
\end{lemma}

\begin{proof}
Suppose there were one. Such a circuit misses both new vertices by
alternation, so it avoids $p$ and $q$. Expand its links.
The expansions are disjoint internally and each alternates between
rim edges and spokes, beginning and ending with rim edges, since the
only exceptional links through $u$ or $v$ have been avoided. In the
residual in $G$ the union of circuits preceding $C_i$ is a connected
bridgeless subgraph, understood as the single vertex $u$ when $i=1$.
Likewise the circuits after $C_{i+1}$ give a connected bridgeless
subgraph containing $v$, possibly just $v$. These subgraphs are
disjoint and $s$ joins them. Explicitly, with $T(X)$ the set of both ends
of spokes with labels in $X$, their vertex sets are
\[
  \{u\}\cup\bigcup_{h<i}T(X_h)
  \qquad\text{and}\qquad
  \{v\}\cup\bigcup_{h>i}T(X_h).
\]
Together with $T(X_i)$ they partition $V(G)$. Every internal vertex of a marked $P$
link belongs to the first, and those of a marked $Q$ link to the
second. Both subgraphs survive intact since only rim edges of the
expanded circuit are deleted.

Contract these subgraphs, identifying their images with the new
vertices of $J$ and $s$ with $e$. In the graph so obtained we see
the residual of $J$, with each additional retained marked link
replaced by a two-edge walk through the appropriate new vertex,
using the two end rim edges of the link. Routing an edge through an
already present vertex preserves connectedness and bridgelessness,
since any cut previously crossed by the edge is crossed by at least
one of the two replacing edges. All physical edges are kept distinct,
including parallel edges. Expanding the contracted vertices into
connected bridgeless subgraphs preserves both properties, as a cut
splitting either of these subgraphs already meets two edges there. This gives a spanning
connected bridgeless subgraph of the residual in $G$, a contradiction.
\end{proof}

\subsection{The distance between marks}

\begin{lemma}\label{lem:dist}
For every pair of opposite marks $p,q$, exactly one spoke of $X_i$ has
one end on each of the two intervals of $L$ between $p$ and $q$.
\end{lemma}

\begin{proof}
By \Cref{lem:insert} and \Cref{cor:chords}, the chord intersection
graph of $J$ is a tree. Deleting the chord $e$ and its ends gives the
diagram on $L$ before insertion. Its intersection graph is connected.
To see this,
a proper nonempty interval of $L$ cannot consist of whole chords.
Otherwise only two light links leave it, and each of the Hamilton
circuits with $P$ and $Q$ would need at least two of them. A disconnected
intersection graph would give such an interval. Indeed take one
component. The ends of every chord outside the component must lie
in one gap between consecutive ends of that component. Otherwise
each arc between its ends would contain a nonempty union of whole
chords of the component, separating the component. A nonempty gap
therefore gives the forbidden interval. Thus deleting $e$ leaves a
connected graph and $e$ has degree one in the tree. Equivalently,
exactly one old chord has one end on each of the two intervals of $L$
between $p$ and $q$ (Figure~\hyperlink{gp:fig:chords}{3}).
\end{proof}

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:chords}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\begin{scope}[xshift=-3.5cm]
\foreach \i in {0,...,9}{\coordinate (p\i) at ({90-36*\i}:1.80);}
\draw[ink,thick] (0,0) circle (1.80);
\foreach \i/\j in {1/3,2/6,5/8,7/9}
  {\draw[black,semithick] (p\i)--(p\j);}
\draw[accent,very thick] (p0)--node[pos=.63,right=1pt] {$e$} (p4);
\foreach \i/\s in {1/1,2/2,3/1,5/3,6/2,7/4,8/3,9/4}
  {\fill (p\i) circle (1.6pt);
  \node at ({90-36*\i}:2.09) {$\s$};}
\foreach \i/\s in {0/p,4/q}
  {\fill[accent] (p\i) circle (2.1pt);
  \node[accent] at ({90-36*\i}:2.09) {$\s$};}
\end{scope}
\begin{scope}[xshift=0cm,yshift=.52cm,
   vertex/.style={circle,draw,fill=white,minimum size=18pt,inner sep=0pt}]
\draw[thick] (0,0)--(4.5,0);
\draw[thick,accent] (1.5,0)--(1.5,-1.3);
\foreach \i in {1,...,4}{\node[vertex] at ({1.5*(\i-1)},0) {$\i$};}
\node[vertex,draw=accent,text=accent] at (1.5,-1.3) {$e$};
\end{scope}
\end{tikzpicture}
\caption{A light circuit after inserting $e$ at the links $p,q$,
and its chord intersection tree. The interval from $p$ clockwise to
$q$ reads $1,2,1$. Only chord $2$ has one end on each side.}
\end{figure}
\endgroup
\ifnum\value{figure}=3\relax\else
  \PackageError{graph-puzzles}{Check references to fig:chords}{}\fi

Scan $L$ from a link and record at each link the subset of labels
encountered oddly many times. These records are distinct by the
same interval argument. Hamming distance counts the labels split
by the corresponding pair of links. By \Cref{lem:dist}, all pairs of
opposite marks have distance one. For consecutive marks in cyclic order all
intervening vertices are on a single physical rim, as each
intervening link is unmarked. There is thus at most one end of
each spoke there. The number of intervening vertices equals the
Hamming distance.

\begin{lemma}\label{lem:marks}
If $1<i<t-1$, then $|X_i|=2$, and $P$ and $Q$ have exactly two marks
each. If $i=1$, then every $Q$ link is marked and $|X_1|\le|X_2|$. If
$i=t-1$, then every $P$ link is marked and $|X_{t-1}|\le|X_{t-2}|$.
\end{lemma}

\begin{proof}
Let $1<i<t-1$. Both $P$ and $Q$ have at least two marks. For $P$, the
union $H$ of the preceding circuits has vertices on both rims and
misses at least the $X_i$ ends on both, so at least two edges of each
rim leave $V(H)$. A rim edge leaving $V(H)$ lies on a circuit of the
chain that meets $V(H)$ and has a vertex outside it. This circuit is
$C_i$, and the edge is the first or the last edge of the expansion of
a marked $P$ link. Each marked $P$ link supplies just two of these
edges, so there are at least two marked $P$ links. The same holds on
the $Q$ side. In a binary cube two different vertices have
at most two common neighbours, with exactly two only at distance
two, by considering which coordinate changes on the first step.
Therefore there are exactly two marks on each side and the four form
a square. Nonalternating cyclic order of these marks would give
$2+1+2+1=6$ vertices on $L$, impossible since $L$ has $2|X_i|$
vertices and $|X_i|$ is even. Alternating order gives four vertices,
so $|X_i|=2$.

Let $i=1$. Write $p$ for the only marked $P$ link, the one through $u$.
There is at least one marked $Q$ link since $X_2\ne\varnothing$.
The intervals from
$p$ to the first and last marked $Q$ links have one vertex each. The
intervals between successive marked $Q$ links avoiding $p$ each have
two vertices by distance two. Since $P$ and $Q$ alternate on $L$, every
$Q$ link is marked. There are $|X_1|$ such links, each containing at
least one $X_2$ spoke. Thus $|X_1|\le |X_2|$. The case $i=t-1$ is
symmetric.
\end{proof}

\section{The end of the chain}\label{sec:final}

\subsection{Excluding a long chain}

\begin{lemma}\label{lem:long}
For the cover in which the two replacement edges have the same colour,
the chain has exactly three circuits.
\end{lemma}

\begin{proof}
Suppose $t\ge5$. Then $|X_i|=2$ for $1<i<t-1$ by \Cref{lem:marks}, and
the two inequalities of that lemma give $|X_1|=|X_{t-1}|=2$ as well.
For $1<i<t$, the four spokes on $C_i$ alternate between $X_{i-1}$ and
$X_i$ in cyclic order. Indeed, in the compression at $X_{i-1}$ both
links on the $C_i$ side are marked, by \Cref{lem:marks}, and hence
each uses one of the two $X_i$ spokes.

Name the two labels of $X_i$ by $+i,-i$, choosing them successively so
that the $A$ joins of successive sets are straight, joining like signs.
The $B$ joins are crossed, since the four spokes on $C_i$ must belong to
a single circuit. On $A$, $s$ lies between $\pm1$, while $B$ has the
edge joining $\pm1$. Take the alternating circuit with rim edges
\[
 \begin{array}{ll}
 A & (+1,+2),\ (-2,-3),\\
 B & (+1,-2),\ (+2,-3)
 \end{array}
\]
and the four corresponding spokes. On deleting these four rim edges,
the two remaining paths on $A$ have label sets $U=\{s,+1,-1,-2\}$ and
its complement, with end labels $+1,-2$ and $+2,-3$. The two on $B$
have label sets $V=\{+1,-1,+2\}$ and its complement, with end labels
$+1,+2$ and $-2,-3$. The spokes $-2,-3,+2,+1$ join these four paths
into a Hamilton circuit of $G$, which passes from the path on $U$ to
the path on the complement of $V$, then to the path on the complement
of $U$, then to the path on $V$, and back. The residual contains this
Hamilton circuit, so it is $2$-connected and the alternating circuit
is removable, a contradiction.
\end{proof}

\subsection{Using all deleted spokes}
By \Cref{lem:long}, $t=3$. The two inequalities of \Cref{lem:marks}
give $|X_1|=|X_2|=2m$, say, so $n=4m+1$. Every link of $C_2$
between visits to $X_1$ contains exactly one $X_2$ spoke.
Thus $C_2$ alternates the two label sets. Each rim has a perfect
matching of joins between them on the labels other than $s$,
supplied by $C_2$. The remaining edges join like sets except for the
two edges at $s$ on each rim. These go to $X_1$ on $A$ and $X_2$
on $B$.

Write $\chi(0)=0$ on $\mathbb Z/n\mathbb Z$, and for $1\le r<n$
write
\[
  \chi(r)=
  \begin{cases}
     1 & r\equiv0,1\pmod4,\\
    -1 & r\equiv2,3\pmod4 .
  \end{cases}
\]
Starting just after $s$ on $A$, the successive sets are
$X_1,X_2,X_2,X_1$ repeated, since the edge at $s$ belongs to $C_1$ and the edge from position one to
two belongs to $C_2$. The remaining joins alternate. Thus
$\chi$ of the distance from $s$ is $1$ on $X_1$ and $-1$ on
$X_2$. On $B$ the roles are exchanged.

Number each rim cyclically once and for all, and let $\pi$ give the
$B$ position of each $A$ label. Since $s$ was arbitrary, we have
\[
  \chi(\pi(j)-\pi(i))=-\chi(j-i) \qquad (i,j\in\mathbb Z/n\mathbb Z).
\]
In particular $R(\pi(j)-\pi(i))=R(j-i)$, where
$R(d)=\sum_z\chi(z)\chi(z+d)$, by multiplying two rows of the identity
entrywise and summing over the permuted columns. We have $\chi(-z)=\chi(z)$ and $R(-d)=R(d)$.
For $0<d<n$ divisible by four,
\[
  R(d)=(n-d-1)-1=n-d-2\ge-1.
\]
Indeed the $n-d-1$ products without wrap and with nonzero arguments
are all $+1$. The $d-1$ products with wrap and with nonzero arguments
alternate starting with $-1$, since $n\equiv1\pmod4$. By symmetry
$R(d)\ge-1$ for every $d$ with $\chi(d)=1$. On the other hand
$R(2)=-(n-3)+1=4-n$, since only the last nonzero product wraps.
For $n\ge9$ this is impossible, as a difference of two must map to
a difference with $\chi=1$.

Thus $n=5$. The two rim pentagons have disjoint adjacencies on their
common label set, so one is the complement of the other, and the
display is the standard Petersen display. This proves the first
assertion of \Cref{thm:display}. The second assertion is proved in
\Cref{sec:exception}.

\section{The weighted statement and the Petersen exception}
\label{sec:weighted}

We now deduce \Cref{thm:weighted}. The reduction to a display in the
next two paragraphs is the statement of \citep[Lemma~4.1]{Z10}, with
antecedents in the proof of \citep[Theorem~2.6]{AZ93} and in
\citep[Section~5]{AGZ94}. The proofs in these sources concern related
notions of minimality, so we give the argument for the definition
used here.

Let $(G,w)$ be a minimal contra pair. At a cubic vertex the incident
weights are $1,1,2$ or $2,2,2$ by evenness. In particular every
component has a heavy edge. The graph is connected, since deletion of
a heavy edge in another component would leave any noncoverable
component intact. A loop in a connected cubic graph would make the
remaining edge at its vertex a bridge. Fix any heavy edge $s=uv$
and take a faithful cover of $G-s$. Its intersection graph, with one
node for each circuit occurrence, is connected. Take a shortest path
from the set of members through $u$ to the set through $v$, allowing
a single node, and extend this path to a spanning tree. If there are
nodes outside the path, one such node is a leaf. Discard its circuit.
The remaining circuits have connected union and still cover $u,v$.
Every other vertex had weighted degree at least four and retains
at least two incidences. Each heavy edge other than $s$ survives,
and precisely the light edges of the discarded circuit disappear.
Restoring $s$ preserves bridgelessness. This contradicts minimality,
so the shortest path uses every node. In particular only the first
and last members contain $u$ and $v$, respectively. Both ends of $s$
therefore had weighted degree four in $G$. As $s$ was arbitrary,
the heavy edges form a perfect matching $M$ and the light edges a
2-factor $F$.

The shortest path is induced. Colour its nodes alternately. The union
of the circuits of one colour uses each member of $M-\{s\}$ once,
so $M-\{s\}$ meets the cut of each component of $F$ evenly. As this
holds for every $s\in M$, the incidences of the ends of $s$
on those components, taken modulo two, are independent of $s$.
If all are zero, connectivity gives just one light circuit. This
circuit is even, since $M$ is perfect. Alternating on it and adding
$M$ to each of the two matchings gives a faithful cover of $G$.
Otherwise every heavy edge joins the same two components, so they
are the only two and both are induced. Both have odd length, since
each has $|M|$ vertices and $|M|-1$ is even. This gives a fixed
display as in \Cref{thm:display}. Minimality excludes a
removable circuit, proving the claimed identification.

\subsection{Verification of the exception}\label{sec:exception}
Take pentagons of steps one and two on the same labels modulo five.
There is no 4-circuit, since it would need two spokes and a common
adjacency. Consequently in \emph{any} display of this graph the
two rims, which have five vertices each, have disjoint adjacency sets
on the labels and are complementary pentagons.
Any circuit whose light-edge deletion is bridgeless must alternate,
since using two light edges at a vertex leaves degree one. The number
of spokes it uses is positive and even. Two would require a common
adjacency. With four, rotate to make $0$ the omitted spoke. The light
edges to be deleted on each rim are the unique perfect matching of the
path on the four other vertices. The retained paths have label sets
\[
  \{4,0,1\},\ \{2,3\} \quad\text{and}\quad
  \{3,0,2\},\ \{4,1\}.
\]
Thus spoke $0$ is a bridge, separating the paths carrying $1,4$ from
those carrying $2,3$. Hence the standard Petersen display has no
removable circuit, which is the second assertion of
\Cref{thm:display}.

The same argument excludes a Hamilton circuit. It would use two or
four spokes. Two would require a common adjacency, and four would
leave precisely the four paths above joined by the spokes other than
$0$, in two components. Since the Petersen graph has girth five, the
complement of every perfect matching thus consists of two induced
pentagons.

The standard weights have vertex sum four, hence even cut sums.
Every edge lies on a circuit, since the rims are circuits and any
two spokes can be joined along the two rims. Thus a cut containing a
heavy edge has weight at least four by parity, and admissibility
follows. A faithful cover would make any of its circuits removable
in the weighted sense by dropping it, since every edge of the
remaining support would still be on a circuit. On deleting any one
heavy edge, suppress its ends and alternate on the two even
rims as in \Cref{sec:chains} to obtain a faithful cover.
This proves minimality and completes the proof of
\Cref{thm:weighted}.\qed

\subsection{The prism conjecture}\label{sec:prism}
We prove \Cref{cor:goddyn}. Let $H$ be a $\sigma$-prism with $n\ge2$,
and let $G$ be the cubic graph obtained from $H$ by deleting one edge
of each pair of parallel edges that joins the two circuits of $H$.
These two circuits form a display of $G$. A circuit of $H$ of length
at least three contains at most one edge of each such pair, so after
an exchange of parallel edges it is a circuit $D$ of $G$. The graphs
$H-E(D)$ and $G-(E(D)\cap E(F))$ have the same vertices and the same
pairs of adjacent vertices, since the second edge of every pair
survives in $H-E(D)$. Thus one of them is $2$-connected exactly when
the other is. A removable circuit for the display alternates and has
length at least four. Hence the removable circuits of $H$ other than
digons correspond, up to exchanges of parallel spokes, to the removable
circuits for the display. If $H$
has none, then the display is the standard Petersen display by
\Cref{thm:display}, and $H$ is the Petersen graph with the edges of a
perfect matching doubled. This proves the prism conjecture.

Both rims of a display have as many vertices as there are spokes. In
a display of the Petersen graph the rims are therefore pentagons, and
the display is the standard one by the first paragraph of
\Cref{sec:exception}. It has no removable circuit. A display of any
other cycle permutation graph differs from the standard Petersen
display, whose graph is the Petersen graph, and so it has a removable
circuit by \Cref{thm:display}.\qed

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}
% Keep reference text explicit for source-based bibliography extractors.

\endgroup
\end{document}